\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,fancyhdr,xcolor,microtype}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\definecolor{ink}{HTML}{15324A}
\definecolor{accent}{HTML}{006961}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\LR}{\mathrm{LR}}
\newcommand{\RS}{\mathrm{RS}}
\newcommand{\E}{\mathbb E}
\newcommand{\cost}{\mathrm{cost}}
\newcommand{\Rz}{R_0}
\newcommand{\Rb}{\overline R}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{accent}\bfseries #1}\quad}
\newcommand{\ep}{\varepsilon}
\newcommand{\pr}{\Pr}
\newcommand{\gam}{\gamma}
\newcommand{\mB}{\mathcal B}
\newcommand{\al}{\alpha}
\newcommand{\be}{\beta}
\newcommand{\dd}{\delta}
\newcommand{\walk}{\mathsf S}
\newcommand{\one}{\mathbf 1}
\newcommand{\cH}{\mathcal H}
\hypersetup{pdftitle={Zero error, sabotage and randomized composition for read-once AND-OR formulas},pdfsubject={Weighted query complexity and composition},pdfauthor={Sebastian Ben Daniel}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Zero error, sabotage and randomized composition\\[4pt]
for read-once AND--OR formulas\par}
\vspace{10pt}
{\large Sebastian Ben Daniel\par}
\vspace{2pt}
{\small Ben-Gurion University of the Negev\par
\texttt{sebastia@post.bgu.ac.il}\par}
\vspace{4pt}
{\small December 2026\par}
\end{center}
\begin{abstract}
Ben-David, Blais, G\"o\"os and Maystre showed that
$R(f\circ g)=\Omega(R(f)\,\LR(g))$ for every partial outer function
$f$, where $\LR$ is linearized randomized complexity, and asked
whether $\LR(g)=\Theta(R(g))$. Meiburg showed that this fails for
some total functions. We show that it holds for read-once formulas.
For every read-once AND--OR formula, at arbitrary depth, with
arbitrary literal negations and unequal positive bit prices, the
zero-error, bounded-error, linearized and sabotage query
complexities agree up to absolute constant factors. Consequently
composition with read-once inner functions is perfect. For a
partial Boolean outer function, substituting such formulas on
disjoint inputs amounts, up to absolute factors, to pricing each
outer variable by the randomized complexity of its own block. In
particular $R(f\circ G)=\Theta(R(f)R(G))$ for every partial $f$
and every read-once AND--OR formula $G$.

First we bound the cost of deciding a formula by the cost of finding
a disagreement between opposite inputs. A decomposition into regions
of one preferred sign permits a common input distribution to account
for many disjoint blocks that cannot be pivotal simultaneously.
For the passage to zero error we decompose the conditional probability
of a decision into martingale increments. This produces local tests
whose false-positive probabilities sum along paths and whose positive
costs sum over antichains. A randomized traversal and local repairs
convert those tests into an exact certificate. The constants are
absolute but not explicit.
\end{abstract}

\section{Results}\label{sec:main}

A read-once formula uses each variable at most once. Throughout,
the gates are AND, OR and NOT, and a bit has a fixed positive price
independent of its value. Complexity measures use the sum of the
prices paid. We write $R$ for randomized query complexity with
error $1/3$ and a worst-case cap, and $\Rb_\ep$ for minimum
worst-input expected cost with error at most $\ep$ on every
input. Thus $R_0=\Rb_0$ denotes the cost of exact evaluation in
expectation. Write $\RS$ for randomized sabotage complexity
\cite{bk} and $\LR$ for linearized randomized complexity
\cite{bbgm}. Section~\ref{sec:pre} recalls both definitions.

\begin{theorem}\label{main}
There is an absolute $A$ such that every read-once AND--OR formula
$G$ with arbitrary literal negations and positive bit prices satisfies
\[
                   R_0(G)\le A\,\RS(G).
\]
Consequently, uniformly in the shape of the formula and its prices,
\[
              R_0(G)=\Theta(R(G))=\Theta(\LR(G))=\Theta(\RS(G)).
\]
For all $0\le\ep<1/2$, with constants independent of $\ep$,
\[
          A^{-1}(1-2\ep)R_0(G)\le\Rb_\ep(G)\le(1-2\ep)R_0(G).
\]
\end{theorem}

\begin{theorem}[Weighted composition]\label{comp}
Let $f$ be any partial Boolean function on $m$ variables and
$G_1,\ldots,G_m$ nonconstant read-once AND--OR formulas on
disjoint inputs. Put $w_i=R(G_i)$. For each of
$Q=R,\Rb_\ep,\LR,\RS$ with $0\le\ep<1/2$ we have
\[
                 Q(f(G_1,\ldots,G_m))=\Theta(Q_w(f)),
\]
where $Q_w$ charges $w_i$ for querying variable $i$. In particular
for identical copies of $G$,
\[
                R(f\circ G)=\Theta(R(f)\,R(G)).
\]
All implied constants are absolute.
\end{theorem}
The domain of the composition is the inverse image of the domain
of $f$. Constant inner functions may be removed by restriction.

\subsection{Context and proof outline}

The relation of randomized complexity to evaluating game trees
goes back to Saks and Wigderson \cite{sw}. Santha \cite{santha}
obtained the exact dependence of expected cost on the error for
a class of read-once formulas. Theorem~\ref{main} gives a uniform
comparison for arbitrary shapes. It makes no claim that the
coefficient in the expected-cost lower bound is optimal.
Al-Dhalaan and Ben-David \cite{ab} showed that for recursively
composed functions the composition limit of zero-error complexity
is the larger of the limits of bounded-error and certificate
complexity. Theorem~\ref{main} converts bounded error to zero
error with a constant loss on every read-once formula.
The lower bound in terms of the number of leaves for a broader
class of read-once formulas in \cite{bd} concerns a different
parameter. Here the comparison is between measures of the same tree.

Ben-David and Kothari \cite{bk} introduced sabotage complexity and
proved an inner composition lower bound with this measure.
Ben-David, Blais, G\"o\"os and Maystre \cite[Theorem 1]{bbgm}
proved $R(f\circ g)=\Omega(R(f)\LR(g))$. Thus their result already
gives the lower bound for identical unit-price blocks once
$\LR(G)=\Theta(R(G))$ is known. For general total Boolean functions,
Meiburg \cite{meiburg} gave a logarithmic separation from the
product. Pednekar and Podder \cite{pp} proved a lower bound with a
logarithmic loss in the outer input size for partial functions.
For unit-cost read-once inner functions, the companion paper \cite{bdc} proves
$\LR(G)\ge0.866\,R_0(G)^{14/15}$ at every depth, and perfect
composition with constants depending on the depth, or on a
compressed Strahler number. It also obtains the sharp bound
$\LR\ge(3R_0+1)/4$ at depth at most four, and exact values for
several classes. Theorem~\ref{main} removes the dependence on the
shape of the formula, at the price of non-explicit constants.
In Section~\ref{sec:compose} we give a direct simulation in both
directions for the weighted statement.

The main comparison has two steps. First we prove
\begin{equation}\label{eq:1}
                  R(G)\le C_*\,\RS(G)
\end{equation}
for an absolute $C_*$. In Section~\ref{sec:cut} we choose a cut
of a subtree maximizing $R/\RS$. If this ratio were large, the
cut would have to carry a large weight in individual input bits.
Sections~\ref{sec:regions} and~\ref{sec:laws} charge work in the
cut to a single sabotage algorithm, including a separate estimate
for the individual bits. We derive the noisy evaluation estimate
used to choose the cut in Appendix~\ref{sec:noise}.

Second we convert decisions to certificates. In
Section~\ref{sec:tests} we prove a general lemma on testing
alternatives in a tree. Testing each one to error inversely
proportional to the height could cost a logarithmic factor. Instead
we split the error of a single decision procedure among alternatives
on a negative path. Sections~\ref{sec:planning} and~\ref{sec:repair}
use this to cover all paths and verify the result. This step
estimates an extremal ratio of one-sided costs. The two extremal
arguments are separate and neither assumes a depth bound.

\section{Preliminaries}\label{sec:pre}
We may assume the formula is nonconstant. Use De Morgan's laws, absorb negations into input conventions, fix
constants and remove redundant gates. Bracket all remaining gates
in binary form. Every rooted subtree can be obtained by restriction
by setting the siblings on its path to neutral outputs. Hence its
$R$ is at most the root's $R$. A cut is an antichain of vertices
meeting every root-to-leaf path. It represents the function by a
logical tree whose variables are the values of the cut subtrees,
called blocks. A cut may consist of the root alone.

\lead{Sabotage orders.}
A sabotage algorithm must find a disagreement between two inputs with opposite outputs. It receives common answers until its first query of a difference and pays up to and including that query. The measure $\RS$ minimizes worst-pair expected price. Take a distribution on adaptive orders that read every bit on
ordinary answers. Run with identical random coins on an opposite
pair, stopping at the first differing position. This is equivalent
to the wildcard model of \cite{bk}. On any partial input consistent
with two opposite completions, the first wildcard occurs no later
than the first difference for those completions. Conversely, set
wildcards at exactly the differences. An order is optimal for the
finite minimax problem, since repeated queries give no new information.

\lead{Linearized complexity.}
For a randomized algorithm with expected cost $c(x)$ and positive
bias $b(x)=1-2\Pr[\text{error on }x]$ on every input, take the
worst ratio $c(x)/b(x)$ and minimize over algorithms to obtain
$\LR$. If the ratio is at most $L$, on any opposite pair $x,y$ the
probability $p$ of querying a difference is at least
$(b(x)+b(y))/2$, by the gap in output probabilities. The mean cost
through the hit or stopping is at most $(c(x)+c(y))/2\le Lp$.
Independent restarts until a hit therefore cost at most $L$ in
expectation. A finite cutoff followed by reading all bits changes
the bound by arbitrarily little, uniformly over the finite set of
pairs. Thus
\[
                         \RS\le\LR\le3R.                               \tag{2}\label{eq:2}
\]
The second inequality uses a bounded-error algorithm.

\begin{lemma}[Common work]\label{charge}
For any nonconstant Boolean function $H$ there is a law of a pair
$(X^0,X^1)$ with $H(X^i)=i$ under which every stopping tree $A$
satisfies, for both $z$,
\[
 \E\cost_A(X^z)\ \ge\ B(A)\ \ge\
               \RS(H)\Pr[A\text{ hits a difference}].                \tag{3}\label{eq:3}
\]
Here $B(A)$ counts expected work through the first difference,
or all work if no difference is queried before stopping.
\end{lemma}
\begin{proof}
Use any optimal law on pairs in the finite minimax game defining
$\RS(H)$. Follow $A$ and on a miss start a fresh optimal sabotage
order, with no use of the previous answers required. On each
fixed pair the fresh order costs at most $\RS(H)$ in expectation.
The combined procedure must cost at least $\RS(H)$ under the
optimal law. Thus $B(A)+(1-\Pr[\text{hit}])\RS(H)\ge\RS(H)$.
The same common work is included in either ordinary run.
\end{proof}

\begin{corollary}[One distribution for all advantages]\label{advantage}
Every nonconstant $H$ has a balanced input law $\mu$ such that
every randomized decision tree $T$ satisfies
\[
 \RS(H)\big(1-2\Pr_\mu[T\ne H]\big)\le \E_\mu\cost_T .
\]
In particular Theorem~\ref{main} gives this inequality with
$R_0(H)/A$ in place of $\RS(H)$ for read-once AND--OR formulas.
\end{corollary}
\begin{proof}
Use a uniformly chosen member of the pair in Lemma~\ref{charge}.
The advantage equals the mean difference of the two output bits
in one-minus-zero order, using common coins. This is at most
the hit probability. Apply \eqref{eq:3}.
\end{proof}

\section{A weighted cut for bounded error}\label{sec:cut}
For a subtree at $v$ write $r_v=R(F_v)$ and $V_v=\RS(F_v)$.
At a cut give each logical leaf $i$ weight $w_i=r_i$ and let $W_v$
be the sum of the weights below a logical vertex $v$, including its
own weight if it is a logical leaf. Write $W=W_{\rm root}$.
Let $S$ be the total weight of those cut blocks consisting of just
one physical bit. For such a bit its $R$ equals its query cost.

For $0<a<1$ give each leaf both prices $U_0^a=U_1^a=w_i$.
At a gate let $s$ be its search sign (one for OR, zero for AND),
and $t=1-s$ its validation sign. The child indices are 1 and 2.
Set
\begin{align}
      U_t^a(v)&=U_t^a(1)+U_t^a(2),\notag\\
      U_s^a(v)&=\max_{j=1,2}\{U_s^a(j)+a U_t^a(3-j)\}.                 \tag{4}\label{eq:4}
\end{align}
Superscripts here indicate a parameter. Write $U_z=U_z^{1/2}$.
Inductively $aU_{1-z}^a\le U_z^a\le W_v$.

\begin{lemma}[Noisy evaluation]\label{noisy}
There is an absolute $C\ge1$ such that, at every cut and every
logical vertex,
\[
                  r_v\le C\sqrt{W_v\max_z U_z(v)}\le C W_v.             \tag{5}\label{eq:5}
\]
\end{lemma}
The proof in Appendix~\ref{sec:noise} uses independent noisy samples of each
block and reuses the same sample sequences on all retries. We may
take $C=2000$.

\begin{lemma}[Many possible pivotal blocks]\label{many}
Suppose $W_v\le H r_v$ at every logical vertex, for some constant
$H\ge1$. Suppose also that $r_u\le M V_u$ for every physical subtree,
with $M\ge1$. For any $0<\ep<1/4$ there is a finite $J=J(H,\ep)$
independent of $M$ and the tree, such that, with $V=V_{\rm root}$,
\[
           W/2\le\ep W+(4CM+J)V,\qquad
           S/2\le\ep W+(2+J)V .                                        \tag{6}\label{eq:6}
\]
\end{lemma}

The first inequality charges work in many disjoint subtrees even
when they cannot all be pivotal at once. The second avoids the
factor $M$ for single bits. The absolute coefficient of $M$ in the
first inequality is important. Sections~\ref{sec:regions}--\ref{sec:laws} prove this lemma.
We first show how it gives the theorem.

\subsection{Choosing the cut}
Among all rooted subtrees of the given formula choose one maximizing
$r_v/V_v$. Call this subtree $F$ and write $r,V$ for its two costs,
$M=r/V$. Since individual bits have ratio one, $M\ge1$.
Choose constants
\[
         K=256 C^2,\qquad H=CK,\qquad \ep=1/(512 C^2).
\]

\lead{Build a cut from below.}
At a leaf keep the leaf. At an internal vertex $v$ join the cuts built
in both children. If their combined weight is at most $K r_v$, use
the joined cut. Otherwise, starting at the singleton cut $\{v\}$,
expand one vertex at a time in any top-down order towards the joined
cut. Stop just before the first expansion that would exceed $K r_v$.
Call $v$ saturated in this case. A binary expansion at $u$ increases
weight by at most $r_u\le r_v$, by restriction. Thus the stored cut
at every saturated $v$ has weight at least $(K-1)r_v$.

In the final cut of $F$, any vertex still present in the logical
tree has below it a pruning of the cut originally stored there.
The weight below it is at most $C$ times the original weight. Indeed
each pruned portion with new leaf $u$ of weight $r_u$ costs at most
$C$ times the weight it replaces by \eqref{eq:5} on that original portion.
Sum over disjoint portions, counting unpruned leaves unchanged.
This compares directly with the original cut, so there is just one
factor $C$ even after many prunings. Hence $W_v\le H r_v$ everywhere.

\lead{Apply \eqref{eq:6}.}
Let $J=J(H,\ep)$ and suppose $M> 8C(2+J)$, increasing $J$ to be
nonnegative if necessary. By the first inequality of \eqref{eq:6},
\[
                   W\le4(4CM+J)V\le20C r .
\]
In particular the root is unsaturated. Stop at the first originally
saturated vertices on all descending paths, or at physical leaves
when there is none. The resulting frontier consists of the saturated
vertices $A$ and certain single bits. All ancestors of this frontier
used both child cuts without pruning. Thus $\sum_{u\in A}r_u\le
W/(K-1)$ and the single bits have weight at most $S$.
Apply \eqref{eq:5} to that frontier to obtain
\[
             S\ge r/C-W/(K-1)\ge r/(2C).
\]
But the second inequality in \eqref{eq:6} gives
\[
       r/(4C)\le S/2\le20 C\ep r+(2+J)r/M<r/(4C).
\]
This contradiction bounds $M$ by an absolute constant, proving
\eqref{eq:1} subject to the two lemmas. \hfill$\square$

\section{A decomposition into regions}\label{sec:regions}
For Lemma~\ref{many} use the prices $U_z$ of Section~\ref{sec:cut}. Put
\[
 E_z=U_z-\tfrac12 U_{1-z},\qquad
 L=E_0+E_1=\tfrac12(U_0+U_1),\qquad u=E_0/L .
\]
At every logical vertex, by \eqref{eq:5} and the assumption $W_v\le H r_v$,
\[
                   W_v\ge L_v\ge c W_v,\qquad c=(2C^2 H^2)^{-1}.         \tag{7}\label{eq:7}
\]
All $E_z$ are nonnegative. At a gate with search sign $s$, let
$l_v$ be the smaller child value of $E_s$. If $\Delta$ denotes
child sum minus parent, then \eqref{eq:4} gives
\[
              E_s=\max_i E_s(i),\qquad
              \Delta E_s=l_v,\quad\Delta E_{1-s}=-l_v/2,\quad
              \Delta L=l_v/2 .                                         \tag{8}\label{eq:8}
\]
In particular $\sum l_v\le2W$.

\lead{Variation between cuts.}
Let $\Phi=Lu^2$. At a vertex $v$ and a cut below it, take $\Delta$
to mean cut sum minus the value at $v$. Then
\[
  \sum_{i\text{ in cut}}L_i(u_i-u_v)^2
      =\Delta\Phi-2u_v\Delta E_0+u_v^2\Delta L
      \le\Delta\Phi+\tfrac32\sum_{x\text{ above cut}}l_x,                \tag{9}\label{eq:9}
\]
where the last sum ranges from $v$ down to but excluding the cut.
This follows by telescoping \eqref{eq:8}. Summing \eqref{eq:9} over successive
partitions at cuts gives a bound of $4W$ for the left sides, since
the $\Phi$ terms telescope, $0\le\Phi\le L$, and the interior gate
sets are disjoint. In particular this holds for the sum over all
individual edges.

\lead{Regions.}
A region has a designated sign $z$. At a gate validating $z$ it
continues in both children. At a gate searching for $z$ it follows
one child and makes the other a separate task called a guard. The
continuing paths end in terminal tasks. Each task is a logical leaf
or the root of a smaller region. Guards and terminals form a cut of
the subtree of the region. In the natural assignment for a region,
terminals have sign $z$ and guards sign $1-z$. Every terminal is
pivotal in this assignment. To make a given guard pivotal, change
just one terminal in the continuation of its gate. The continuation
then has sign $1-z$, and all siblings higher on the path are still
neutral. We need sufficiently many terminals to distribute these
changes.

\subsection{Ensuring enough terminal weight}
\begin{lemma}\label{regions}
There is a decomposition of the stated form with total $W_v$ over
all region roots at most $400W/c$. At every continuing vertex $v$
the terminals below it in that region have total weight at least
$\beta W_v$, where $\beta=c/8$. This holds also at the region root.
\end{lemma}
\begin{proof}
Choose an initial sign $z$ with $E_z/L\ge1/2$. Inherit the
designation down the tree, switching whenever the fraction of the
inherited sign falls below $1/4$. A switch changes $u$ from its
value at the preceding designation point by at least $1/4$.
Apply \eqref{eq:9} to cuts of the next switches, ending at leaves if needed.
The sum of $L$ at switches is at most $64W$.

At each gate searching for the current $z$ take a child $i$ minimizing
$E_z(i)$ as guard. Its $E_z(i)=l_v$. If this is at least $L_i/8$,
charge $L_i$ to $8l_v$. Otherwise $|u_i-u_v|\ge1/8$, and use the
edge version of \eqref{eq:9}. The sum of $L$ at guards is at most
$16W+256W$. Start a new region at each internal guard or switch.
A switch on an edge already used as guard gives just the guard task.
These choices do not change how the designations are inherited.

\lead{Additional cuts.}
Within each preliminary region work up from the bottom. Each terminal
contributes $W_i$. Let $p_v$ be the available terminal mass. Add at
validation and use only the continuation at search. Where
$p_v<E_z(v)/2$, end the region above at $v$ if it has a parent in
the region, and pass $W_v$ upwards as a terminal instead. This starts
a separate region with the same designation at $v$. At an original
region root one can simply keep the computed value.

A failure of this test cannot occur at search since the continuing
child has $E_z$ equal to the parent's. At validation the value before
any reset is at least the sum of the two children's $L_i/8$, hence
at least $L_v/8$. Indeed a continuing child has the designated
fraction at least $1/4$ and has passed the test or been replaced by
a terminal. This proves the terminal bound using \eqref{eq:7}.
The same bound holds at the root $v$ of a region started by a
reset. Its terminals are those collected below $v$ by the
bottom-up pass, of total mass $p_v$. The argument just given shows
$p_v\ge L_v/8$ whether or not $v$ failed the test. At any added
cut the mass before resetting is less than $E_z(v)/2$. By \eqref{eq:8},
$E_z(v)$ is the sum of terminal $E_z$ plus $\sum l_x/2$ at validation
nodes inside that piece. Hence $\sum l_x/2>E_z(v)/2\ge L_v/8$ there.
These pieces have disjoint interiors, so the added cuts cost at most
$8W$ in $L$. Including the root and using \eqref{eq:7} proves the lemma.
\end{proof}

\subsection{Allocation and transcript bounds}\label{sec:alloc}
\lead{A fractional assignment within a region.}
Use $I$ for the set of guard tasks and $B$ for the terminal tasks.
There exist numbers $\pi_{ij}\ge0$ with
\[
 \sum_{j\in B}\pi_{ij}=1\ (i\in I),\qquad
 \sum_{i\in I}W_i\pi_{ij}\le W_j/\beta\ (j\in B),                        \tag{10}\label{eq:10}
\]
supported on terminals $j$ in the continuation of the gate of $i$.
Here a terminal child itself counts as its own continuation subtree.
Give terminal $j$ capacity $W_j/\beta$. Process the guards deepest
first, assigning mass $W_i$ to available terminals below their
gates. At a gate $v$ with a guard, all earlier assignments into its
terminal set come from descendant guards. These guards and the
current one have total mass at most $W_v$, and the terminal capacity
there is at least $W_v$ by Lemma~\ref{regions}. The eligible terminal
sets in two branches are disjoint. Thus the procedure succeeds.
Divide the assigned amounts by $W_i$ to obtain \eqref{eq:10}.

\lead{Limiting the number of regions.}
For any $\delta>0$ cut the decomposition at a fixed region depth
where the sum of weights of roots cut off is at most $\delta W$.
Indeed with the initial region at depth zero, some depth from
1 through $\lceil400/(c\delta)\rceil$ works by Lemma~\ref{regions},
possibly cutting nothing. A cut-off root is a single task for its
parent. Its actual function has $r_v\ge W_v/H$. We will keep the
ability to switch the sign of such a task but need not mark anything
inside it.

\lead{Transcript distances.}
For a stopping tree $A$ let $d_A(P,Q)$ be total variation of the
transcripts under input laws $P,Q$. One can include the independent
coins of $A$. Write $c_P(A)$ for its mean cost under $P$.
We use two elementary facts.
\begin{itemize}
\item If two product laws differ only on one factor, we may fix
all other inputs and use the induced stopping tree on that factor,
then average the bound. This follows from convexity of total
variation. Costs in the factor are counted only there.
\item Stop $A$ just before the first query taking the work in a
specified set of blocks above a cap $b'>0$, and flag this event $D$.
The original transcript records whether $D$ happens. Writing $A'$
for the stopped tree, we have
\[
             d_A(P,Q)\le d_{A'}(P,Q)+\Pr_P[D].                          \tag{11}\label{eq:11}
\]
Indeed, in the sum of the smaller masses of the common stopped
transcripts only the flagged leaves can lose overlap on refinement.
We may use either law for the probability term.
\end{itemize}

\section{Changing the law to make a mark pivotal}\label{sec:laws}
\begin{lemma}\label{flex}
For any nonconstant Boolean function with weighted bounded-error
cost $r$ and $0<\delta<1$, there are laws $P_0,P_1$ on the respective
output classes with
\[
             d_A(P_0,P_1)\le\delta+ B_\delta c_{P_s}(A)/r
                   \quad (s=0,1)                                      \tag{12}\label{eq:12}
\]
for every stopping tree $A$. Here $B_\delta$ is absolute for fixed
$\delta$.
\end{lemma}
\begin{proof}
Take $m=\lceil4/\delta^2\rceil$. Against every pair of opposite
words consider deterministic tests with cap $r/(2m)$, with payoff
acceptance on the one word minus acceptance on the zero word.
If there is no law on pairs bounding every payoff by $\delta$,
finite minimax gives a randomized test with pointwise gap
$>\delta$ on every pair. Threshold $m$ independent trials at the
midpoint of the minimum positive and maximum negative acceptances.
Chebyshev gives error at most $1/(m\delta^2)\le1/4$ at cost at most
$r/2$, impossible. The two marginals of the resulting law bound
transcript distance for every capped test since any transcript
event can be used as the acceptance set. Use \eqref{eq:11} and Markov for
the cap to get \eqref{eq:12} with $B_\delta=2m$.
\end{proof}

\lead{The inductive requirements.}
At a task of weight $w$ we will have disjoint marked subtrees
labelled by $d$, each assigned a mass $m_d>0$, with
$\sum m_d\le w$. There is auxiliary data $Z$, specifying for each
label a nonempty set of coordinates in that mark. We seek two laws
$P_0,P_1$ giving the indicated root values, and one law $Q_d$ for
each label, with the following properties.
\begin{enumerate}
\item Under $Q_d$, switching just the indicated set in mark $d$
changes the task's output. The output before the switch may be
either sign.
\item For each fixed value of $Z$ and every ordinary stopping tree,
for either $s$, we have
\begin{align}
 d_A(P_s,P_{1-s})&\le\delta+B c_{P_s}(A)/w,                           \tag{13}\label{eq:13}\\
 \sum_d m_d\,d_A(P_s,Q_d)&\le\delta w+B c_{P_s}(A).                  \tag{14}\label{eq:14}
\end{align}
\end{enumerate}
The laws in these inequalities are conditional on $Z$. The same data
are used for all the laws. We will choose laws for each desired
tolerance $\delta$ with $B$ allowed to depend on that tolerance,
$H$, and the remaining number of regions. The choice of marks,
their masses and the data distribution are independent of the
tolerance.

\subsection{Initial tasks}\label{sec:initial}
For a cut-off region root use \eqref{eq:12} on its entire function with
$r_v\ge W_v/H$ and no marks. Now consider a logical leaf block
with weight $w=r_v$. We assign it marks totaling $w$.

\lead{Choosing a subtree to vary.}
Starting at the root of this block follow a child of larger $r$
until reaching either a subtree $H_0$ of cost at most $w/(2C)$,
or a single physical bit, whichever comes first. The larger child
has cost at least its parent's divided by $2C$ by \eqref{eq:5}. Thus
$r(H_0)\ge w/(4C^2)$. Denote by $\mB$ all the side subtrees on
this path. Giving them neutral outputs makes the block output the
value of $H_0$.

If $H_0$ is a bit with price greater than $w/(2C)$, mark that bit
alone, with mass $w$. Fix side subtrees to neutral words. To get
$P_s$ give the bit value $s$. Use either law for $Q_d$, and indicate
the singleton difference in $Z$. Any transcript distance here is
at most the probability of probing the bit. Thus \eqref{eq:13}--\eqref{eq:14} hold
with $B=2C$. In particular a block originally consisting of just one
bit is treated this way and its mark has exactly its query cost.

\lead{All other cases.}
Here $r(H_0)\le w/(2C)$. By \eqref{eq:5} on the cut consisting of $H_0$
and the side subtrees, $D=\sum_{d\in\mB}r_d\ge w/(2C)$. Mark every
side subtree, with $m_d=w r_d/D\le2C r_d$. Independently in each
mark sample the pair in \eqref{eq:3} for its neutral sign. Put all these
pairs in $Z$, indicating their differences. Use the neutral members
in every ordinary input law. In $H_0$ take \eqref{eq:12} for the desired
sign to obtain $P_s$. To obtain $Q_d$ select the sign for $H_0$
making mark $d$ pivotal, namely the neutral sign of the parent
gate at which $d$ branches off. All other path gates have neutral
siblings. For each fixed $Z$ the only change of law is in $H_0$,
so \eqref{eq:12} and $r(H_0)\ge w/(4C^2)$ give \eqref{eq:13}--\eqref{eq:14}.

\lead{Independence for charging work.}
In the ordinary laws, signs for blocks and changes at higher regions
will be chosen independently of $Z$. Thus each side mark sampled
by \eqref{eq:3} is used at its neutral member with everything outside the
mark independent of its pair. For a marked bit the set indicated
by $Z$ is fixed. Conditioning on $Z$ is used for transcript
comparisons only. We average it out before applying \eqref{eq:3}.

\subsection{Combining the laws in one region}
Let the weight of the region be $w$. Give each task $i$ laws as
in Section~\ref{sec:laws} with tolerance $a>0$ and common coefficient $B_0\ge1$,
to be fixed before choosing the coefficient at the parent.
Take independent auxiliary data in all tasks and fix their values
for this proof. Conditional on these values, let $P$ be the product
of task laws for the natural assignment of Section~\ref{sec:regions}. Let $P^j$
switch a single terminal $j$ to its other law. All choices of
indices use fixed weights independent of the data. Put
\[
         P_z=P,\qquad P_{1-z}=\sum_{j\in B}\frac{W_j}{\sum_{k\in B}W_k}P^j
\]
where $z$ is the designated sign and $B$ the terminal set.
These have the stated outputs by pivotality. Write $c_i$ for
expected work of $A$ in task $i$ under $P$ and $c_P=\sum c_i$.
By \eqref{eq:13} and Lemma~\ref{regions},
\[
       d_A(P,P^j)\le a+B_0 c_j/W_j,\qquad
       d_A(P,P_{1-z})\le a+B_0 c_P/(\beta w).                           \tag{15}\label{eq:15}
\]

For a terminal task $i$ put $P^{[i]}=P$. For a guard task $i$ put
$P^{[i]}=\sum_{j\in B}\pi_{ij}P^j$ using \eqref{eq:10}. In either case $i$
is pivotal at its parent-region level. Its law inside $P^{[i]}$
is its unchanged natural law and is independent of all other tasks.
For any label $d$ in $i$ define $Q_d$ by replacing just that task's
law in $P^{[i]}$ by its own pivotal law $Q_{i,d}$. This makes the
indicated switch change the output of the entire region, regardless
of which sign $Q_{i,d}$ supplies. Write $t_i=d_A(P,P^{[i]})$. The
first change of law has bounded total cost, since \eqref{eq:10},\eqref{eq:15} give
\[
                    \sum_i W_i t_i\le a w+B_0 c_P/\beta .              \tag{16}\label{eq:16}
\]

\lead{The work after the first change.}
The mean work in $i$ under $P^{[i]}$ could differ considerably
from $c_i$. Instead stop $A$ just before spending more than
$\tau W_i$ in $i$, for a small fixed $\tau>0$. For the stopped
tree, by \eqref{eq:14} in $i$, fixing outside inputs and averaging, the sum
of $m_d$ times transcript distances between $P^{[i]}$ and $Q_d$
over marks of $i$ is at most $(a+B_0\tau)W_i$. For the original
tree the probability under $P^{[i]}$ of exceeding this cap is at
most $c_i/(\tau W_i)+t_i$ by comparison with $P$ on this event.

By \eqref{eq:11}, the triangle inequality and $\sum_{d\in i}m_d\le W_i$,
\[
 \sum_{d\in i}m_d\,d_A(P,Q_d)
            \le (a+B_0\tau) W_i+c_i/\tau+2W_i t_i .
\]
Summing over tasks and using \eqref{eq:16} shows
\[
     \sum_d m_d\,d_A(P,Q_d)\le(3a+B_0\tau)w+(1/\tau+2B_0/\beta)c_P.     \tag{17}\label{eq:17}
\]
For an arbitrary desired tolerance $\delta\in(0,1)$ first set
$a=\delta/16$ in every child, then choose $\tau=a/B_0$.
Both bounds \eqref{eq:15},\eqref{eq:17}, with the latter divided by $w$, are at
most $\delta/4+D c_P/w$ for a finite common $D\ge1$.
To use the opposite law for cost, truncate all of $A$ at total
cost $\delta w/(4D)$. On that stopped tree both bounds are at
most $\delta/2$, so the triangle inequality gives at most $\delta$
for the analogue of \eqref{eq:17} with $P_{1-z}$, after division by $w$.
Now \eqref{eq:11} under $P_{1-z}$ adds at most $4D c_{P_{1-z}}(A)/(\delta w)$.
This proves \eqref{eq:13}--\eqref{eq:14} on either sign with a finite new coefficient.
The number of iterations is bounded by Section~\ref{sec:alloc}, so the final
coefficient depends only on $H$ and the chosen tolerances.

\begin{proof}[Proof of Lemma~\ref{many}]
Cut off region weight at most $\ep W$ as in Section~\ref{sec:alloc}. Use
\eqref{eq:13}--\eqref{eq:14} with $\delta=\ep/2$ at the root and take either ordinary
law $P_s$. Run an optimal sabotage order on ordinary answers, stopping
before total work would exceed $2V$. For mark $d$ let $h_d$ be
the probability of probing its indicated difference set, averaging
over the data as well. On $Q_d$ this probability is at least $1/2$
by Markov's inequality on the opposite pair obtained by switching
that set. The event is a transcript event given the data. By \eqref{eq:14}
and the mass of omitted marks, for a constant $J=J(H,\ep)$,
\[
                \sum_d m_d h_d\ge W/2-\ep W-JV .
\]
The same lower bound with $S/2$ in place of $W/2$ holds when summing
only over the original single-bit blocks.

Average over the data as in Section~\ref{sec:initial}. For each side mark, fixing
everything outside and applying \eqref{eq:3}, its work is at least $V_d h_d
\ge m_d h_d/(2CM)$. For a marked bit its cost per hit is at least
$m_d/(2C)$, and exactly $m_d$ for the original single-bit blocks.
All these charges are for disjoint work under the same ordinary law.
Their sum is at most $2V$. This gives \eqref{eq:6}.
\end{proof}

\section{Tests for alternatives on a tree}\label{sec:tests}
We now prove the zero-error comparison using \eqref{eq:1}. Take a nonconstant formula $F$ with the binary conventions of Section~\ref{sec:pre}. Fix a desired sign $z$ and call it positive.
In these coordinates a validation requires both children positive
and a search requires at least one. At a subtree $H$ put $a(H)=D_z(H)$,
where $D_z$ is the largest $a$ for which a fixed law of opposite
pairs gives
\[
       \E\cost_T(X^z)\ge a\pr[T\text{ hits a difference}]
                  \quad\text{for every stopping tree }T .              \tag{18}\label{eq:18}
\]
A stopping tree can stop without an answer. All ordinary input
sets are finite. One may omit repeats in decision and stopping
trees, so the largest charge is attained.

\begin{lemma}\label{basic}
The prices are restriction monotone and satisfy
\[
 \RS(H)\le D_z(H)\le4\RS(H),\qquad D_{1-z}(H)\ge D_z(H)/4 .
\]
At validation $a(H)\ge a(H_1)+a(H_2)$. At search
\[
                \min_i a(H_i)\le(8/9)a(H).                            \tag{19}\label{eq:19}
\]
\end{lemma}
\begin{proof}
The lower bound is Lemma~\ref{charge}. For the upper bound, run an optimal sabotage order
up to a cap $2\RS(H)$, stopping before exceeding the cap. This
hits every pair with probability at least $1/2$.

In fact a law giving charge $a$ in \eqref{eq:18} gives $a/4$ on the opposite
side too. Fix a deterministic tree. At a node let $p$ be the
probability of reaching it on $X^z$ and $u$ the probability of
reaching it on both inputs. Truncate before the first node with
$u<p/2$. The loss in hit probability is at most the sum of $u$
over truncation nodes. This is at most the sum of $p-u$ there,
which is at most the hit probability of the truncated tree, by
disjointness and the earlier hit on those runs. Thus at least half
the original hit probability remains. At all probes made by the
truncated tree $p\le2u$, so its $z$ cost is at most twice the
expected common cost through a hit or earlier stopping of the original tree, which in turn is at most the original opposite cost. Apply \eqref{eq:18} and average over coins.

Restriction monotonicity follows by filling fixed inputs identically
and simulating their queries for free. At validation use independent
positive members of child pairs and switch a single child to negative
with probability proportional to its price. Conditional on the other
block inputs, the probes of a child form a stopping tree, so \eqref{eq:18} adds.

At search let $l=\min_i a(H_i)$ and presample independent child
pairs. Use a logical OR on positivity and pair the all-negative word
with a uniform singleton positive word. Each positive logical answer
can be charged $l$ and each negative answer $l/4$. Indeed simulate
a physical tree by learning a logical answer at the first probe of a
difference of the corresponding child pair. Earlier answers are common.
Conditional on the logical word and the other pair, the expected
physical cost in the child covers this logical charge by \eqref{eq:18} and
the preceding opposite-side argument. Conditional on the presampled
pairs, the logical probes form a stopping tree and a logical hit
is exactly a physical hit. Testing a single position costs at least
$5l/8$ for hit probability $1/2$. Testing until a hit costs at least
$9l/8$ for probability one. These suffice after deleting probes
following a known hit. Thus $a(H)\ge9l/8$.
\end{proof}

\lead{Constructing the tree.}
Starting at $F$, keep both children at validation. At search keep
only a child of larger $a$ price, choosing either in a tie. Place
the omitted subtree as an alternative $Q_v$ at the search vertex
$v$. A literal that is reached is itself an alternative at a leaf.
A validation has no alternative. This gives a rooted tree with
unary and binary vertices. Its alternatives partition the inputs.
At a vertex $v$ let $F_v$ be its original subtree and put
\[
       B_v=a(F_v),\quad B=B_{\rm root},\qquad q_v=a(Q_v)
                                \quad\text{if a site is present}.
\]
We call a vertex with an alternative a site. A path is covered if
some site on it has a positive alternative. By induction, $F_v$
is positive exactly when every path from $v$ to a leaf below it
is covered within that subtree. We have
\[
 \sum_{u\text{ child of }v} B_u\le B_v,\qquad
 q_v\le(8/9)B_v\text{ at a nonleaf site},\qquad
              \sum_{i\in\pi}q_i\le16B_v                               \tag{20}\label{eq:20}
\]
for each path $\pi$ from $v$ downward, summing over its sites.
For the last inequality set off-path validation siblings positive.
The resulting search over the alternatives on a full path has
addition for $D_{1-z}$. Apply Lemma~\ref{basic} twice.
In particular the sum of $B$ prices on an antichain is at most $B$.

\subsection{Local tests with two simultaneous bounds}
Here is a general decision-tree lemma. It uses only the path
representation and a bounded-error algorithm on the entire tree.
For a site $i$ a test can accept or decline, using only inputs in
$Q_i$. The true-input cost $c_i$ is its maximum expected cost on
positive inputs of $Q_i$. Write $\ep_i$ for its maximum acceptance
probability on negative inputs of $Q_i$.

\begin{theorem}\label{detector}
Suppose a decision algorithm for the path representation has cost cap
$L$ and error at most $\dd$ on every input, where $0<\dd\le1/40$.
There exist tests, one for each site, satisfying simultaneously
\begin{align}
 \pr[\text{accept on }x]&\ge 1/5
               &&(Q_i(x)\text{ positive}),                             \tag{21}\label{eq:21}\\
 \sum_{i\in A}c_i&\le4L
               &&(A\text{ any antichain of sites}),                    \tag{22}\label{eq:22}\\
 \sum_{i\in\pi}\ep_i&\le4\dd
               &&(\pi\text{ any root-to-leaf path}).                   \tag{23}\label{eq:23}
\end{align}
\end{theorem}

\lead{Proof by separating linear constraints.}
Restrict to tests satisfying \eqref{eq:21}, a nonempty compact convex set
of randomized trees at each site. Write \eqref{eq:22} as one linear inequality
for each choice of the antichain and a positive input at each of
its sites. Similarly write \eqref{eq:23} for each path and each choice of
negative inputs along it. It suffices to satisfy every nonnegative
weighted sum of these inequalities with tests that may depend on
the weights. This follows by separation from the negative orthant
for the vector of left sides minus right sides.

Normalize the two collections of weights separately, choosing any
probability distribution for a collection of total weight zero.
For the antichain distribution let $\al_i$ be the inclusion probability
of $i$ and $\mu_i$ the conditional positive input law there.
For the path distribution let $\be_i$ be the probability of passing
through $i$ and $\nu_i$ the conditional negative input law there.
Choose arbitrary laws of the indicated signs at zero probabilities.
In particular
\[
                  \sum_{i\in\pi}\al_i\le1                               \tag{24}\label{eq:24}
\]
on every path. We will satisfy both weighted inequalities separately.
Only the one-site marginals are needed. The following auxiliary
experiment constructs new joint input laws from these marginals.

\subsection{A path in a negative input}\label{sec:neg}
In each subtree define positive and negative experiments. For the
negative experiment choose a path by the given path distribution
conditional on reaching the subtree. Equivalently use the induced
branching probabilities, extending them arbitrarily at vertices
of zero reach probability. All sites along the path receive
independent negative inputs of laws $\nu_i$. All subtrees off the
path receive independent positive experiments. This is a negative
input, since the chosen path is uncovered.

In a positive experiment proceed as follows.
\begin{itemize}
\item At a validation take independent positive experiments in both
children.
\item At a nonleaf site $i$, with probability $\al_i/2$ activate the
site. Give it an independent input of law $\mu_i$ and put a negative
experiment in its child. Otherwise give it a negative input of law
$\nu_i$ and put a positive experiment in its child.
\item At a leaf always activate it and use $\mu_i$.
\end{itemize}
The definitions recurse on size and always give the stated signs.

\lead{One change of input.}
For any site $i$, consider the negative root experiment with the
path conditioned to pass through $i$, and replace just $i$ by a
positive input. If $\be_i=0$, use the fixed path down to $i$
and the specified branching probabilities below it, with the same
off-path rule. Replacing $i$ makes the whole input positive,
regardless of the particular positive input there.

If the replacement uses $\mu_i$, this is precisely the conditional
law of the positive root experiment given the following event $H_i$.
All site ancestors of $i$ remained inactive on descent in the
positive experiment, and $i$ was activated. Indeed the siblings
off this descent are independent positive experiments, and below
the activation the continuation is a negative experiment. By \eqref{eq:24},
\[
           \pr[H_i]\ge
               \left(1-\sum_{j\text{ strict site ancestor of }i}
                                  \al_j/2\right)\al_i/2
                            \ \ge\ \al_i/4 .                            \tag{25}\label{eq:25}
\]
The event comparison is needed only at $\al_i>0$. Different
$H_i$ can occur simultaneously. This causes no extra cost since
the queried input sets of different sites are disjoint.

\lead{Why these laws are paired.}
A single decision procedure in the positive experiment must pay for
all the activations in \eqref{eq:25}. In the negative experiment one procedure
has to deal with every site along the one path. To split its error
among those sites we use conditional probabilities of the final
decision.

\subsection{Splitting the error of one decision}
Fix a negative path $\pi$. Presample the off-path inputs and a
deterministic seed of the given decision algorithm $T$.
Condition on those data for the moment. The remaining randomness
in the negative experiment is the product of the $\nu_i$ on
$\pi$. Expose the transcript of $T$, padding by null steps to a
fixed length. Define
\[
        Z_t=\pr_{\rm neg}[T\text{ says positive}\mid
                             \text{transcript through step }t].
\]
On the support this is a martingale in $[0,1]$, ending at the
indicator of a positive decision. Set $Y_i(0)=0$ and
\[
       Y_i(t)=\sum_{s\le t}
          \one\{\text{step }s\text{ probes }Q_i\}(Z_s-Z_{s-1})
                                         \quad(i\in\pi).                \tag{26}\label{eq:26}
\]
The choice at step $s$ is determined before the answer. These
martingales have orthogonal increments across times and disjoint
increments at a given time. Thus at the terminal time $n$,
\[
       \sum_{i\in\pi}\E_{\rm neg} Y_i(n)^2
          \le \E_{\rm neg}(Z_n-Z_0)^2\le\E_{\rm neg} Z_n .              \tag{27}\label{eq:27}
\]

\lead{The test at $i$.}
Draw the negative path through $i$ and simulate the experiment
and $T$ as above, using the supplied input for $Q_i$. All data
outside $Q_i$ can be sampled for free. Compute \eqref{eq:26} from the
negative laws and the observed transcript. Accept at the first
$Y_i(t)\ge1/2$ or at an answer in $Q_i$ that leaves the negative
support. Decline at the end otherwise. The conditional probabilities
use only the sampled off-path inputs, seed and observed answers,
even if unobserved path inputs were sampled in advance.

\lead{Negative inputs averaged under the prescribed laws.}
There is no exit from support. Stopping the square submartingale
$Y_i^2$ at the crossing gives acceptance probability at most
$4\E_{\rm neg}Y_i(n)^2$ for each fixed path, off-path data and
seed. Sum \eqref{eq:27} and average over all these choices. Since $T$ errs
with probability at most $\dd$ on every negative input, we get
\[
              \sum_i\be_i\pr_{\nu_i}[\text{accept at }i]\le4\dd .      \tag{28}\label{eq:28}
\]
This is the required weighted form of \eqref{eq:23}.

\lead{Every positive input at $i$.}
Replace the $i$th block by a fixed positive input, keeping all
other laws. Stop at acceptance or at the end, at time $\sigma$.
If the negative support is left, assign $Z_\sigma=1$ and include
the corresponding increment in \eqref{eq:26}. An exit can occur only at
$i$. Until stopping, increments at all other sites still have
conditional mean zero. Indeed the observed transcript specifies
separate consistency conditions on the path blocks. Given the
path, seed and off-path data, changing the input at $i$ has no
effect on the conditional law at any other block along a
positive-probability negative prefix. Therefore
\[
                   \E Y_i(\sigma)=\E Z_\sigma-\E Z_0 .                 \tag{29}\label{eq:29}
\]
Here we have resumed averaging also over the seed, off-path data
and the path through $i$. The starting mean is at most $\dd$.
Let $p$ be the acceptance probability of the test. The full
run of $T$ on the changed input says positive with probability
at least $1-\dd$. On no acceptance, $Z_\sigma$ is that full
run's positive indicator. Hence $\E Z_\sigma\ge1-\dd-p$.

On acceptance $Y_i(\sigma)\le3/2$, since it was below $1/2$ and
the final increment is at most one. Without acceptance it is at
most $1/2$. Combining these facts with \eqref{eq:29} gives
\[
                   1-2\dd-p\ \le\ \tfrac12+p,
                    \qquad p\ge\tfrac14-\dd\ge\tfrac15 .
\]
This proves \eqref{eq:21} separately for every positive input, with no
averaging over its choice.

\lead{Positive cost under the prescribed laws.}
The cost of the test on a $\mu_i$ input is bounded in expectation
by the probes of $T$ in $Q_i$ on the switched experiment of
Section~\ref{sec:neg}. By \eqref{eq:25} and disjointness,
\[
 \begin{aligned}
   \sum_i\al_i\E_{\mu_i}\cost(\text{test at }i)
     &\le 4\sum_i \E_{\rm pos}
                  [\one_{H_i}\cost_{Q_i}(T)]\\
     &\le4L .
 \end{aligned}
\]
Together with \eqref{eq:28} and the separation argument, this proves
Theorem~\ref{detector}. \hfill$\square$

The result applies to arbitrary disjoint Boolean alternatives in
this path representation. Nothing about their internal structure
is used. In particular their difficult positive and negative
distributions need not arise from one simultaneous coupling.

\section{Finding a cover of the paths}\label{sec:planning}
\subsection{Repeated tests with cheap negative calls}
Take $\dd=10^{-7}$. Apply Theorem~\ref{detector} using independent
repetition of the algorithm of \eqref{eq:1}. Thus $L\le C B$ for
an absolute $C$. In the following $C$ can increase from line to
line. Also each $Q_i$ has a decision algorithm of error at most
$1/3$ and cap $C q_i$ by \eqref{eq:1}. Every bit in $Q_i$ costs at
most $q_i$, by restriction to that bit.

We use independent tapes at the sites. At a site $i$ run stages
$k=0,1,\ldots$ as requested, ending permanently at the first success.
Write $K_i$ for the first successful stage, infinity if none.
Stages use independent randomness.

\begin{lemma}\label{stages}
The stages can be chosen so that the following bounds hold
for each fixed input.
\begin{itemize}
\item If $Q_i$ is true, each stage fails with probability at most
$1/4$. The expected total cost through success is at most
$C(c_i+q_i)$.
\item If $Q_i$ is false, a requested stage has conditional expected
cost at most $C q_i$. Moreover
\[
       \E[2^{K_i}\one_{\{K_i<\infty\}}]\le16\ep_i ,
\]
where the variable in the expectation is defined as zero at infinity.
\end{itemize}
\end{lemma}
\begin{proof}
Use up to 32 independent trials per stage, stopping at the first
success. In each trial start a walk at zero taking steps $+1,-1$
according to independent positive or negative decisions for $Q_i$
from the cap-$Cq_i$ algorithm. Kill the trial on reaching $-3$.
First require survival of $64(k+1)$ steps. Then run one independent
test from Theorem~\ref{detector}, still killing the trial at $-3$.
Take another step before each new $q_i$ units of test cost. More
precisely, before a probe ensure that the number of extra steps
is at least the ceiling of the cumulative test price through that
probe divided by $q_i$, taking only the extra steps needed.
Success requires acceptance by the test and survival.

On true inputs the walk survives forever with probability at least
$7/8$, by the supermartingale $2^{-\walk_t}$ for walk position
$\walk_t$. A trial succeeds with probability at least $7/40$,
so the stage failure probability is at most $(1-7/40)^{32}<1/4$.
A trial costs at most $C((k+1)q_i+c_i)$ in expectation.
Summing with the geometric reach probabilities proves the claim.

On false inputs the expected time to $-3$ is at most nine by
the drift bound, first stopping also at a finite horizon. Thus
the walk and the metered work of the test together have expected
price at most $Cq_i$ per trial, independently of $k$. Also
$\E 2^{\walk_t/2}\le(2\sqrt2/3)^t$ for the unrestricted walk,
so survival of $64(k+1)$ steps has probability at most
\[
           2^{3/2}(2\sqrt2/3)^{64(k+1)}\le4^{-(k+1)} .
\]
The independent test has acceptance probability at most $\ep_i$.
Thus the chance of success at stage $k$ is at most
$32\ep_i4^{-(k+1)}$. Multiplying by $2^k$ and summing proves the
lemma.
\end{proof}

\subsection{A bound for arbitrary choices on paths}
Use a \emph{hierarchical order} of the leaves. Give the two
children of each branching vertex a uniform random order, all
independent, and visit whole child subtrees in that order.
Consider any fixed subset of requested leaves. For each requested
leaf $i$, fix an arbitrary site $w(i)$ on its path. Process these
leaves in hierarchical order. When a requested leaf is still
uncovered, select $w(i)$ and cover its whole subtree. Earlier
selections are still counted, even when a later one covers them.

\begin{lemma}\label{order}
Give every site a nonnegative weight $d_v$, with maximum sum $D$
on any antichain. The expected sum of the weights of all selected
sites is at most $2D$.
\end{lemma}
\begin{proof}
Write $W_v$ for the maximum antichain weight below or at $v$,
so $W_v\ge d_v$ at sites and $W_v\ge\sum_u W_u$ over the children.
Presample a run in each subtree, stopping with a report if it
would select a site strictly above that subtree. The report
names the outside site and does not yet pay for it. A run makes
no report if it completes locally.

We prove that conditional on local completion the expected cost
is at most $2W_v$, and conditional on each possible outside report
it is at most $W_v$. Only positive-probability conditions matter.
At a leaf this follows directly. At an internal node condition
on the children's reports or completions. Their runs are
independent and their report identities are independent of the
order at this node.

If all children complete, add their conditional bounds. Otherwise,
only children before the first reporting child can complete.
Conditional on which reporting child comes first, each completing
child precedes it with probability at most $1/2$. Indeed there
are at most two children. The expected work before the report,
including that of the reporting child, is at most $\sum_u W_u$.
If it names $v$, pay at most $W_v$ more and complete. Otherwise
pass the report upward. Averaging gives both conditional estimates.
At the root there is no outside report.
\end{proof}

\subsection{Proposing a cover on a positive input}\label{sec:proposing}
Give stage $k$ at site $i$ priority $2^k B_i$, smaller first.
Use a fixed tie order independent of the hierarchical order.
Process all leaves in hierarchical order. When an uncovered leaf
is reached, visit the stages on its path in priority order up to
the first success. Cache all previous outcomes at each site.
Select the successful site and cover all leaves below it.
On a true root input every path contains a true alternative, so
the procedure finishes almost surely. Section~\ref{sec:closing} handles negative
root inputs.

\lead{A fixed-tape description.}
For each site of finite $K_i$, write $s_i=2^{K_i} B_i$.
Presample all tapes. Each path has a fixed first successful site
$w$, the minimum of the $s_i$ on that path with the prescribed
tie order. The procedure has exactly the selections of
Lemma~\ref{order}. Once a site is selected no path through it
is processed again. Let $J$ be the set of all selected sites,
including those that are later covered by other selections.

\begin{lemma}\label{plan}
On every positive input the expected cost of proposing the cover
is at most $C B$.
\end{lemma}
\begin{proof}
For a true site $i$, the event of starting any test there is
independent of its own tape. If stage zero succeeds on that first
visit, $i$ is selected. Hence the probability of a visit is at
most $4/3$ times the probability of selection. The entire work
at a visited true site is bounded by its work through success.
By Lemmas~\ref{stages} and~\ref{order} the expected cost in true
sites is bounded by
\[
       C\,\E\sum_{i\in J}(c_i+q_i)\le C(4L+B)\le C B ,
\]
using \eqref{eq:20} and \eqref{eq:22} on antichains. We conditioned on the tapes
only when applying the order lemma to the fixed weights.

\lead{False sites.}
Each newly requested false stage has conditional expected cost
at most $Cq_i$. Thus it suffices to bound in expectation the sum
of $q_i$ over all these requests, counted once per stage.
On a single processed path ending at priority $s$, this sum is
at most
\[
  \sum_{k\ge0}\ \sum_{\substack{i\text{ on path}\\B_i\le 2^{-k}s}} q_i
              \le\sum_{k\ge0}16\cdot2^{-k}s=32s .                      \tag{30}\label{eq:30}
\]
Indeed the inner sum is over a suffix, so \eqref{eq:20} applies at its
first site. The same upper bound allows already cached stages.
The expectation comparison for random numbers of requests follows
by summing over the pre-request events, or by monotone convergence.
It remains to show $\E\sum_{i\in J}s_i\le C B$.

\lead{False selections.}
Over all false sites, whether selected or not, the expected sum
of finite $s_i$ is at most $16\sum_i B_i\ep_i\le64\dd B$.
To see the last inequality, send mass $B$ from the root down to
leaves so that at each vertex $v$ its mass is at least $B_v$.
This is possible by \eqref{eq:20}, sending excess arbitrarily.
Integrate \eqref{eq:23} along these paths.

\lead{True selections.}
At a true site $\E 2^{K_i}\le\sum_{k\ge0}2^k4^{-k}=2$.
Conditional on all other tapes and the order, the indicator of
selection of $i$ is nonincreasing in $K_i$. In fact improving
its priority can only change a path's choice to $i$. If any
selection changes before the previous selection of $i$, the
first changed selection must then be $i$ itself. Thus by the
nonpositive covariance of increasing and decreasing functions
of a single variable,
\[
             \E[s_i\one_{\{i\in J\}}]\le2B_i\pr[i\in J].
\]
Lemma~\ref{order} with weights $B_i$ bounds the sum by $4B$.
This bounds the expected charge in \eqref{eq:30} and finishes the proof.
\end{proof}

\lead{Why the two budgets are different.}
A positive test can be expensive if its false-positive probability
is very small. It is enough to pay its mean cost on the sites that
are actually tried, using the antichain inequality \eqref{eq:22}. Negative
tests can be charged instead to \eqref{eq:30}. A false acceptance can cause
a later repair, which will use the path inequality \eqref{eq:23}.

\section{Verification and local repairs}\label{sec:repair}
For an original subtree $H$ and a sign $s$, let $P_s(H)$ denote
the minimum worst $s$-input expected cost of an algorithm exact
on all inputs. Use the finite extremal ratio
\[
                  M=\max_{H,s}\frac{P_s(H)}{D_s(H)},                    \tag{31}\label{eq:31}
\]
over subtrees of the original binary tree, including the root and
all literals, and both signs. Assume $M\ge2$ or the result already
follows. We use \eqref{eq:31} to compare finite optima. In particular direct
calls below are to existing exact algorithms, including on a
subtree attaining the maximum.

\lead{Two exact algorithms for a block.}
We can run the algorithms for the two signs concurrently, in
order of simulated cumulative price through the next probe divided
by the respective speed. Stop when either finishes. At equal speeds
the expected cost on either input sign is at most $8M a(H)$ by
Lemma~\ref{basic}. At speeds $1$ for the positive algorithm and
$1/32$ for the negative one, the costs on positive and negative
inputs respectively are at most
\[
                 (33/32)M a(H),\qquad 132M a(H).                       \tag{32}\label{eq:32}
\]
Indeed through the finishing time of the correct-side algorithm
the other one incurs at most its relative speed times the first
algorithm's price. This argument permits unequal individual bit
prices.

\lead{The first exact checks.}
Keep only the outermost sites of $J$, those with no selected strict
ancestor. They form an antichain $\cH$ meeting each path exactly
once. Test $Q_i$ at each $i\in\cH$ by \eqref{eq:32}, using fresh randomness.
At a literal simply read it. The total expected cost for the true
members, even conditional on the proposal, is at most
\[
             (11/12)M B ,
\]
by \eqref{eq:20}, since $(33/32)(8/9)=11/12$ and literal cost is at most
$M B_i/2$. A false member of $\cH$ is possible only if a false
site had a successful stage. On discovering one, evaluate the
whole original subtree $F_i$ directly with the equal-speed
algorithm. This can include a repeat of the first check. Over
false members the expected cost of both operations is at most
\[
          140M\sum_{i:Q_i\text{ false}}B_i\pr[K_i<\infty]
                           \ \le\ 140\cdot64\dd\,M B ,                 \tag{33}\label{eq:33}
\]
as in Section~\ref{sec:proposing}. A true $F_i$ settles that entire region.

\lead{Uncovered regions.}
The only remaining requirements are those $i\in\cH$ for which
$F_i$ is false. Call their set $I$. As the root is true, each
such $i$ has a true alternative strictly above it. Use a fresh
hierarchical order, with one representative leaf below each
$i\in I$. Any leaf below $i$ will do, for instance the leftmost,
provided it is fixed before the order is drawn. Lemma~\ref{order}
allows an arbitrary fixed set of requested leaves and an arbitrary
fixed site on each of their paths. Conditional on $I$, both are
determined by the input. When an uncovered representative is reached, start
strictly above its $i$ and test alternatives upwards by equal-speed
exact algorithms until the first true one. Mark its entire region
covered. Every such operation preserves the validity of an
eventual positive answer.

To bound this cost, define the following antichain $U$ for
analysis, using the actual input. Descend from the true root
through both children at validation. At a search follow the
kept child if true. If the kept child is false, put the search
vertex in $U$ and stop this descent. Also put every reached literal
in $U$. All reached subtrees are true. In particular every site
of $U$ has a true alternative.

Each $i\in I$ lies strictly below a member $u$ of $U$, since
otherwise its subtree would have been reached and would be true.
For such a $u$ the kept child is false. Fix one path witnessing
this fact, all its sites strictly below $u$ being false on that
path. If any $i\in I$ lies below $u$, then $\cH$ has no member
at or above $u$ on the path. This follows from the antichain
property. So the fixed path must contain a false site with a
successful stage. By \eqref{eq:23} and Lemma~\ref{stages},
\[
       \pr[I\text{ has a member below }u]\le16\sum_{j\in\pi}\ep_j
                                               \le64\dd .             \tag{34}\label{eq:34}
\]
This uses only one fixed path per $u$, regardless of the number
of incorrect descendants.

Condition on $I$. Within each affected $u$ the last upward searches
never go above $u$. The site selected for a representative, if
it is processed, is predetermined by the input and $i$. By \eqref{eq:20}
the sum of $q_j$ tested on that ascent is at most $16B_w$ if
the first true site is $w$. By Lemma~\ref{order}, the conditional
expected sum of these $B_w$ within $u$ is at most $2B_u$.
The exact calls use fresh coins and cost at most $8M q_j$ in
expectation. By \eqref{eq:34} the total expected additional cost is at most
\[
             256M\sum_{u\in U} B_u\,64\dd\le256\cdot64\dd\,M B.        \tag{35}\label{eq:35}
\]
Neither the antichain $U$ nor the paths for \eqref{eq:34} have to be known
to the algorithm.

\subsection{Closing the comparison}\label{sec:closing}
Choose a subtree and sign attaining \eqref{eq:31}, and apply the construction
with that subtree as the root $F$ and that sign as positive.
All the prices and inequalities used above still hold for this
choice. The proposed procedure, including verification, terminates
almost surely on every positive input. Its answer is justified
by positive certificates covering every path, so a negative input
cannot cause an erroneous positive answer. To have finite exact
algorithms on both signs, stop after a fixed number of steps and
read the remaining bits if needed. The positive-input probability
of the latter event tends uniformly to zero on the finite domain.
The extra expected cost on that side tends to zero as well.

Taking the infimum, Lemma~\ref{plan} and \eqref{eq:32}--\eqref{eq:35} give
\[
   M B=P_z(F)\le C B+
      \left(\frac{11}{12}+396\cdot64\dd\right) M B .
\]
For $\dd=10^{-7}$ the coefficient is less than $23/24$.
Thus $M\le24C$, an absolute bound. For the full original formula
use equal-speed simulation on the two signs and Lemma~\ref{basic}
to obtain
\[
            \Rz\le2\max_s P_s\le8M\RS .
\]
The reverse bound $\RS\le\Rz$ follows by stopping an exact
algorithm at the first difference. Also $\RS\le3R$ by independent
restarts of a bounded-error algorithm, and $R=O(\Rz)$ by truncation.
This proves the zero-error bound. \hfill$\square$

To obtain the remaining parts of Theorem~\ref{main}, recall
\eqref{eq:2} and observe that the same restart argument gives
$(1-2\ep)\RS(G)\le\Rb_\ep(G)$. With probability $1-2\ep$
evaluate exactly and otherwise output a fair coin. This proves
the corresponding upper bound.

\section{Composition with unequal inner functions}\label{sec:compose}

We prove Theorem~\ref{comp}. Let $H=f(G_1,\ldots,G_m)$ with
$w_i=R(G_i)$. By Theorem~\ref{main} there is an absolute $b>0$
such that
\[
           b w_i\le\RS(G_i)\le R_0(G_i)\le b^{-1}w_i .
\]
We can assume $0<b\le1$.

\lead{Simulating the outer algorithm.}
Run a weighted algorithm for $f$, answering each query $i$ by an
independent exact evaluation of $G_i$. The answers have the
correct joint law on each fixed physical input. Conditional on
the outer path, the expected cost is at most $b^{-1}$ times
its price. This proves the upper bounds for $\Rb_\ep$ and
$\LR$, including error zero. For sabotage, evaluate as on the
first physical input of the pair, stopping on encountering a
difference. One must have found a difference by the end of the
first block queried where the two logical words disagree.
The same bound holds for the mean price through this hit.

\lead{Simulating the physical algorithm.}
Independently for each $i$, presample a pair of opposite inputs
to $G_i$ as in Lemma~\ref{charge}. By \eqref{eq:3} every stopping tree's
expected work through its first hit, or all its work on a miss,
is at least $b w_i$ times the probability of a hit.

Given a logical input $x$, simulate a physical algorithm on
the members specified by $x$. The simulator can supply common
bits for free. It queries $x_i$ upon the first physical probe
of a difference in pair $i$, and remembers the answer. Fix
$x$ and all other pairs. The probes in block $i$ form a stopping
tree on that block. Thus the expected simulated physical cost
is at least $b$ times the expected weighted logical cost, by
summing over blocks. This holds with arbitrary interleaving.

For $\Rb_\ep$ the simulated error on each $x$ is at most $\ep$.
For $\LR$ both cost and signed bias are averaged over physical
inputs with the same correct answer $f(x)$, so a bound on the
ratio carries over with factor $1/b$. For sabotage, fix opposite
logical words $x,y$ and use the same pairs on both. On a block
where $x_i=y_i$, condition on the other pairs and stop its induced
tree at any global hit outside the block. On a block with
$x_i\ne y_i$, do the same on the ordinary $x$ input and charge
only through its first local hit. The indicated outside stopping
rule is available given the other pairs and $x,y$. The first
global physical hit occurs at precisely the first simulated
logical query with $x_i\ne y_i$. The same expected cost comparison
therefore applies through that query. This proves both directions
for $\RS$.

Finally $R$ and $\Rb_{1/3}$ are within absolute factors for any
partial function with positive prices. The nontrivial direction
uses a fixed number of independent trials to get error at most
$1/6$ and then truncates at six times their worst-input expected
cost, adding at most $1/6$ error. This proves Theorem~\ref{comp}.
\hfill$\square$

\lead{Scope of the result.}
Bit prices are positive throughout; we do not treat zero prices.
The constants $C_*$ and $A$ are absolute but far from explicit,
and the argument gives no useful value for $R_0/\RS$. Sharp
constants are known only in restricted classes \cite{bdc}. The argument also
does not require rounding a single stopping tree exactly. In
particular, the local tests of Theorem~\ref{detector} are chosen
jointly using the entire decision procedure. Their two bounds are
for paths and antichains of one tree of alternatives. They do not
address packing arbitrary overlapping partial assignments under
a maximizing distribution for exact evaluation.

\appendix
\section{Noisy evaluation of weighted trees}\label{sec:noise}
We prove Lemma~\ref{noisy}. Suppose each sample of logical bit $i$
costs $w_i$ and gives the correct answer with probability at least
$2/3$, independently for a fixed input. For a block of weight $r_i$
use a fresh bounded-error algorithm for each sample. Set
$\gam=1/\sqrt2$, $U'_z=U_z^\gam$. H\"older's inequality inductively
gives
\[
                             U'_z(v)\le\sqrt{W_v U_z(v)} .             \tag{A.1}\label{eq:A.1}
\]
At validation use the sum of two square roots. At search apply the
same inequality to each arm of \eqref{eq:4}, using the factor $1/2$ under the
square root in the second term. Thus it suffices to give a noisy
algorithm with cost at most $2000\max_z U'_z$.

\lead{A common source of samples.}
Use one independent infinite sample sequence per leaf and fix one
independent uniform order of the two children per internal node.
For every invocation, use these same orders and restart each
leaf at the beginning of its sequence. Pay only for newly exposed
samples. Each call has confidence demands $k_0,k_1\ge4$ for the two
possible answers.

At a leaf, walk from zero by $+\log 2$ for a one and $-\log 2$ for
a zero. Answer one when the walk reaches or crosses $k_1$ and zero
upon reaching or crossing $-k_0$. In the true direction the drift
per sample is at least $(\log 2)/3$. The exponential of the negative
of the walk in that direction is a nonnegative supermartingale.
Thus the chance ever to reach an incorrect threshold at distance $l$
is at most $e^{-l}$. The expected time to reach distance $k$ in the
correct direction is at most $3(k+\log 2)/\log 2$. Both assertions
follow by stopping at the indicated hit or at step $n$, using the
overshoot bound for the second, and then letting $n$ tend to infinity.

\lead{A call at an internal node.}
Let $s$ be the search sign and $t=1-s$. Put
\[
               \lambda_i=\log\frac{U'_s(1)+U'_s(2)}{U'_s(i)}
                   \quad (i=1,2).
\]
Start at level $l=4$. In the fixed order call each child $i$ with
search demand $k_s+\lambda_i$ and validation demand $l$. Immediately
return $s$ upon that answer from any child. If both answer $t$ and
$l=k_t$, return $t$. Otherwise both answered $t$ at a lower level.
Set $l=\min(l+1,k_t)$ and repeat. All demands may be real. A finite
call terminates almost surely, by induction using the leaf walks.
Truncation below ensures a finite worst-case cost.

\subsection{Error probabilities and shared work}
Fix the true input. At each vertex let $E$ be the supremum of the
demands of any wrong answers, over all calls to it, with value zero
if there are none. These random variables use the common sequences
and orders. For $l\ge4$,
\[
                   \Pr[E\ge l]\le e^{-l},\qquad \E E\le5e^{-4}.         \tag{A.2}\label{eq:A.2}
\]
At a leaf this is the walk estimate. At a true validation, a wrong
answer of demand at least $l$ requires a wrong answer from some child
of demand at least $l+\lambda_i$ and $\sum e^{-\lambda_i}=1$.
At a true search a fixed winning child must have answered wrongly
at the final level. This also proves the bound for suprema, by limits
from below and the minimum demand four. Integrate the tail for the
second bound.

For $k\ge4$, let $Z_v(k)$ be the total weighted length of the
\emph{union} of sample prefixes needed by all calls at $v$ with
true demand at most $k$ and unrestricted other demand. Thus it
counts the longest necessary prefix at each leaf separately.
The events here are measurable by considering all finite possible
sample prefixes and call histories with feasible demands. We claim
\[
            \E Z_v(k)\le(300+6k)U'_z(v),\qquad z=F_v(x).               \tag{A.3}\label{eq:A.3}
\]
The time to hit the correct leaf threshold suffices for all such
calls, so the claim holds there. At true validation use the sum of
the child bounds with the same $k$.

\lead{One winning child $j$.}
Let the other child be $i$, $u=U'_s(j)$ and $v'=U'_t(i)$.
Work in $j$ is at most $Z_j(k+\lambda_j)$. A call to $i$ is possible
only if $i$ is first or $E_j\ge4$, an event of probability at most
$p=(1+e^{-4})/2$ independent of the entire subtree $i$. Its true
demand is always at most $5+E_j$, since reaching any later level
requires a wrong answer from $j$ at the preceding level. Thus
conditioning on the order and the subtree $j$ gives
\[
 \E Z_v(k)\le (300+6k)u+6\lambda_j u+[300p+6(5+\E E_j)]v'.
\]
Here $\lambda_j u\le U'_s(i)\le v'/\gam$ by $\log(1+x)\le x$
and \eqref{eq:4}. Since $300(\gam-p)>6(1/\gam+5+5e^{-4})$,
the display is at most $(300+6k)(u+\gam v')$. This proves \eqref{eq:A.3}
by the search arm for $j$.

\lead{Two winning children.}
If both children have the search sign, each $i$ can be called only
if it is first or its sibling has a wrong answer at demand at least
four in some invocation. Again this event is independent of the
subtree $i$ and has probability at most $p$. Writing $u_i=U'_s(i)$,
the work is bounded by
\[
           \E Z_v(k)\le p\sum_i(300+6k+6\lambda_i)u_i
                      \le p(306+6k)\sum_i u_i .
\]
We used $\sum_i\lambda_i u_i\le\sum_i u_i$. By averaging the two
arms in \eqref{eq:4} and using $U'_t(i)\ge\gam u_i$,
\[
             U'_s(v)\ge\tfrac12(1+\gam^2)\sum_i u_i
                          \ge\gam\sum_i u_i .
\]
This proves \eqref{eq:A.3} in the last case.

Invoke the root with both demands four. The probability of a wrong
answer is at most $e^{-4}$ by \eqref{eq:A.2}. Stop before exceeding cost
$6\cdot324\max_z U'_z$, with an arbitrary answer upon truncation.
By \eqref{eq:A.3} this adds at most $1/6$ error. The cap is less than
$2000\max_z U'_z$, so \eqref{eq:A.1} proves \eqref{eq:5} and completes the proof
of Lemma~\ref{noisy}. \hfill$\square$

\lead{Dependence of the constants.}
The numerical $C$ is fixed before choosing $K,H,\ep$. These determine
$c,\beta$ and a bound on region depth in Section~\ref{sec:alloc}. All coefficients
for \eqref{eq:13}--\eqref{eq:14} are then obtained by finite recursion from \eqref{eq:12}, with
no use of $M$. The only occurrence of $M$ in \eqref{eq:6} is through charging
the marked subtrees in \eqref{eq:3}. Thus Section~\ref{sec:cut} bounds the extremal ratio
by a genuine absolute constant, however large.

\section*{AI Disclosure}
Generative AI tools were used substantially in this work. The proofs of
Theorems~1 and~2 (Sections~2--9 and Appendix~A) were developed with
OpenAI Codex, working from a research plan and directions
given by the author, through a sequence of working notes accompanied by
scripts that check finite cases and the numerical inequalities. Anthropic's
Claude Opus 5.5 audited the complete argument, recomputing each constant
and quantitative inequality, and drafted the abstract, Section~1, the
related-work discussion and the bibliography in their present form; the
bibliographic entries were then checked against the cited sources.
The author has read and verified every step of the proofs and takes
full responsibility for the correctness of the paper. No AI tool is an
author.
\end{document}